\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={A uniform Kakeya maximal inequality for planes over finite fields},pdfauthor={Bodi Shaibat},
 pdfsubject={Finite-field Kakeya maximal estimates. Version 1.0. 10.5281/zenodo.25712158},
 pdfkeywords={Kakeya maximal operator, finite fields, Grassmannians, Lean}}
\allowdisplaybreaks[1]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep\bfseries #1\ #2.]\normalfont\ignorespaces}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep\bfseries #1\ #2\ \normalfont(#3).]\normalfont\ignorespaces}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\head}[1]{\par\addvspace{.6\baselineskip}\Needspace{3\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\qedsymbol}{\ensuremath{\square}}
\newcommand{\qed}{\unskip\nobreak\hfill\penalty50\hskip.4em\hbox{\qedsymbol}}
\newenvironment{proof}[1][Proof]{\par\addvspace{.48\baselineskip}\Needspace{2.9\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}{\ifhmode\qed\else\nobreak\noindent\hfill\qedsymbol\fi\par\addvspace{.55\baselineskip}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}\setlength{\parsep}{0pt}}\item\relax\small\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Lin}{\operatorname{Lin}}
\newcommand{\T}{T_{n,k}}
\newcommand{\N}{\mathbb N}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{A uniform Kakeya maximal inequality for planes over finite fields}{opening}
\begin{center}
{\LARGE\bfseries A uniform Kakeya maximal inequality\\[3pt]for planes over finite fields\par}
\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{5pt}
{\small\itshape Preprint, version 1.0\quad $\cdot$\quad 28 December 2026\par}
\vspace{3pt}
{\small\href{https://doi.org/10.5281/zenodo.25712158}{doi:10.5281/zenodo.25712158}\par}
\end{center}

\begin{abstract}
In each direction of a $k$-plane in $\mathbb F_q^n$, choose the translate on which
the sum of $|f|$ is largest. We prove that the $n$th power mean of these
sums is bounded by $5e$ times the counting $\ell^{n/k}$ norm of $f$.
The constant is independent of the field, the dimension and the rank.
This proves Conjecture~4.13 of Ellenberg, Oberlin and Tao throughout
its exponent range. The main step assigns a weight to each $(k-1)$-plane
by counting affinely independent tuples. These weights work for
every way of assembling the slices into a $k$-plane. We also determine
the sharp moment constant for lines with directions $(1,y)$, and give a
Lean~4 formalization of both estimates.
\end{abstract}
\tableofcontents

\section{A maximum in each direction}\label{intro}
A plane can carry a large sum because its points all have comparable
weights, or because most of the weight lies on a much smaller flat.
This distinction matters when the plane is allowed to move. For each
direction one may translate it to capture whichever concentration
is most favourable.

Let $K=\mathbb F_q$ be a finite field and let $V$ have dimension $n$ over $K$.
Write $\Gr_k(V)$ for the set of $k$-dimensional linear subspaces, with
uniform probability measure. For $f:V\to\R$ set
\[
   \T f(U)=\max_{a\in V}\sum_{u\in U}|f(a+u)|,
   \qquad U\in\Gr_k(V).
\]
Thus both the sum along a plane and the input norm use counting measure.
The maximum is taken separately for each $U$.

For instance, on $K^2$ give the origin weight $q$, the other points
on the axis $t=0$ weight zero, and all remaining points weight one.
Every nonvertical direction has a line of mass $2q-1$ through the
origin. All vertical lines have mass $q$. In Theorem~\ref{line}
this difference between directions will explain the role of a
coordinate chart in the sharp constant.

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize
\emph{2020 Mathematics Subject Classification.} Primary 42B25. Secondary 05B25.\par
\smallskip
\emph{Author contributions and use of AI.} Bodi Shaibat directed the research.
OpenAI Codex developed the mathematical arguments, wrote the Lean formalization
and drafted the manuscript. ChatGPT assisted with mathematical review and editing.
\end{minipage}
\clearpage
\begin{theorem}\label{main}
Let $1\le k<n$, $1\le p\le n/k$ and $0<s<\infty$. If
$s(p-1)\le (n-k)p$, then
\begin{equation}\label{eq:main}
   \big(\E_{U\in\Gr_k(V)}(\T f(U))^s\big)^{1/s}
       \le 5e\Big(\sum_{v\in V}|f(v)|^p\Big)^{1/p}.
\end{equation}
For $p=1$ the same estimate holds with the supremum over directions
and constant one.
\end{theorem}

When $k=n$ there is just one direction and every translate is $V$.
For the admissible input exponent $p=1$ the estimate is an equality with
constant one. For $k<n$ the main assertion is the endpoint
\begin{equation}\label{eq:endpoint}
   \E_U(\T f(U))^n
      \le k\,2^{n-1}\min(k,2e)^n
             \Big(\sum_{v\in V}|f(v)|^{n/k}\Big)^k .
\end{equation}
We shall prove it first on the set of graphs of all linear maps from a
fixed $k$-space to a fixed complement, with uniform measure on these
graphs. We call this set a graph chart.

\head{The conjecture.}
Ellenberg, Oberlin and Tao~\cite[Conjecture~4.13]{eot} allow a
constant depending on $n$ and $k$. Their output uses counting measure
with the factor $|\Gr_k(V)|^{1/s}$ on the right. Dividing by this
factor gives our convention. Their line theorem settles $k=1$, and
their Theorem~4.15 treats higher-dimensional planes with a mixed norm.
Koh and Kwak~\cite[Theorem~1.2]{kk} take a norm over affine planes.
Here a single exceptional translate can determine the entire contribution
of a direction.

The exponent restrictions can be read from two tests. The constant
function one gives $q^k\le Cq^{n/p}$. For the indicator of a fixed
$k$-plane the left side is at least $q^k|\Gr_k(V)|^{-1/s}$.
Counting ordered bases gives
\[
  |\Gr_k(V)|=\prod_{i=0}^{k-1}\frac{q^n-q^i}{q^k-q^i}
               \asymp_{n,k}q^{k(n-k)} .
\]
Letting $q$ grow gives $s(p-1)\le(n-k)p$.

\head{From sets to weights.}
A set with at least $M$ points on a translate in each direction
has cardinality at least $(M/(5e))^{n/k}$ by~\eqref{eq:main}.
For this question see Ellenberg and Erman~\cite{ee} and Dhar, Dvir
and Lund~\cite{ddl}. In particular, the latter use a reduction to
lines. Our purpose is to allow the mass on the chosen translate to
vary with the direction and to sum its full $n$th power. The main
difficulty is to do so without losing a factor for each possible
scale of concentration.

\head{The line estimate.}
The reduction uses an inequality in dimension $d+1$, where $d=n-k$.
The individual lines have first coordinate running through $K$.
This restriction to a chart is important for the equality statement.

\begin{theorem}\label{line}
Let $d\ge1$ and $g:K\times K^d\to[0,\infty)$. For arbitrary
$b_y\in K^d$ indexed by $y\in K^d$,
\begin{equation}\label{eq:line}
 \E_{y\in K^d}\Big(\sum_{t\in K}g(t,b_y+ty)\Big)^{d+1}
 \le (2-1/q)^d\sum_{t,z}g(t,z)^{d+1}.
\end{equation}
For each $q$ and $d$ the displayed constant is best possible.
\end{theorem}

For indicators of sets containing a full line of each chart direction,
\eqref{eq:line} recovers the almost Kakeya set bound of Bukh and
Chao~\cite[Theorem~10]{bc}. Dhar~\cite[Theorem~1.10]{dhar} proves a
weighted estimate over all line directions with moment factor $2^{d+1}$.
The proof here uses polynomial multiplicities, following the line of
work initiated by Dvir~\cite{dvir} and developed in~\cite{dkss,bc,dhar}.
We keep track of the drop in degree when extracting a transverse
coefficient. That drop determines the factor $2q-1$.

\section{Counting the slices of a plane}\label{reduction}
Suppose for the moment that $k\ge2$. Put
\[
 m=k-1,\qquad d=n-k,\qquad D=d+1,\qquad P=n/k .
\]
In particular $m+D=n$. Choose coordinates
$V=X\times Z$, where $X=K^m$, $Y=K^d$ and $Z=K\times Y$.
By homogeneity take $f\ge0$ and $\sum_V f^P=1$. The zero function
is immediate.

For $B\in\Lin(X,Z)$ and $w\in Z$ put
\[
  A(B,w)=\{(x,Bx+w):x\in X\},\qquad
  S(A)=\sum_{v\in A} f(v),\qquad \mu(A)=\sum_{v\in A} f(v)^P .
\]
For fixed $B$, the sets $A(B,w)$ partition $V$. A line in the
$w$-space therefore indexes $q$ disjoint slices whose union is a
$k$-plane. The line estimate requires us to assign the weights of all the
slices before choosing the line.

\subsection{A weight independent of the line}
For each slice define $h(A)\ge0$ by
\begin{equation}\label{eq:weight}
  h(A)^D=\sum_{r=0}^{m}q^{rD}
        \sum_{(v_0,\ldots,v_r)\in\mathcal I_r(A)}
                       \prod_{j=0}^r f(v_j)^P .
\end{equation}
Here $\mathcal I_r(A)$ consists of the ordered affinely independent
tuples of length $r+1$ in $A$. At $r=0$ the term is $\mu(A)$.
The factor $q^{rD}$ compensates for the probability that the tuple
lies in a slice of the chosen direction.

\begin{lemma}\label{average}
For uniform $B\in\Lin(X,Z)$ one has
\[
              \E_B\sum_{w\in Z} h(A(B,w))^D\le k .
\]
\end{lemma}
\begin{proof}
Fix an ordered tuple $v_i=(x_i,z_i)$. If it contributes for any $B,w$,
its projections $x_i$ are affinely independent, since projection
is an affine isomorphism on the slice. In that case the equations
\[
                   B(x_i-x_0)=z_i-z_0,\qquad 1\le i\le r,
\]
hold with probability $q^{-rD}$. Indeed, extend the $r$ independent
differences to a basis of $X$ and prescribe $B$ on that basis.
There is then just one choice $w=z_0-Bx_0$.
After cancellation with $q^{rD}$ the contribution at this $r$ is
bounded by the sum over all tuples, namely $(\sum_V f^P)^{r+1}=1$.
There are $m+1=k$ possible values of $r$.
\end{proof}

\begin{lemma}\label{slice}
With $c_k=\min(k,2e)$, every slice satisfies
\begin{equation}\label{eq:slice}
       S(A)^n\le c_k^n h(A)^D\big(\mu(A)+q^{-1}\big)^m .
\end{equation}
\end{lemma}

We prove Lemma~\ref{slice} in Section~\ref{local}. Its last factor
accounts for the mass on a slice and includes a reserve of $q^{-1}$.
Over the $q$ slices of a plane these reserves sum to one.

\subsection{Assembling the slices}
\begin{proposition}\label{chart}
Assume Lemma~\ref{slice} and Theorem~\ref{line}. Then
\eqref{eq:endpoint} holds on the graph chart of $k$-planes.
\end{proposition}
\begin{proof}
For each linear map $L:X\to Y$ and each $y\in Y$, choose an intercept
$b=b(L,y)$ maximizing the mass of the plane
\begin{equation}\label{eq:plane}
          \{(x,t',Lx+b+t'y):x\in X,\ t'\in K\}.
\end{equation}
These are all translates of the graph direction indexed by $(L,y)$,
since translation in $(x,t')$ can be absorbed into $b$. Denote the
maximum by $M(L,y)$.

Write $B=(B_1,B_2)$ with values in $K\times Y$. For fixed $B,y$ use
\[
      Lx=B_2x-(B_1x)y,\qquad w_t=(t,b(L,y)+ty).
\]
In the slice $A(B,w_t)$ the second coordinate is $t'=B_1x+t$.
Substitution gives exactly~\eqref{eq:plane} as $t$ runs over $K$.
Write $A_t=A(B,w_t)$. Taking $n$th roots in~\eqref{eq:slice} and
using H\"older with exponents $n/D$ and $n/m$ gives
\begin{align*}
 M(L,y)^n
  &=\Big(\sum_t S(A_t)\Big)^n\\
  &\le c_k^n\Big(\sum_t h(A_t)\Big)^D
                \Big(\sum_t\mu(A_t)+1\Big)^m
   \le c_k^n 2^m \Big(\sum_t h(A_t)\Big)^D.
\end{align*}
The last step uses disjointness and $\sum_V f^P=1$.

For fixed $B$ apply~\eqref{eq:line} to $w\mapsto h(A(B,w))$.
Although $L$ varies with $y$, the theorem allows the chosen intercept
to vary with it. Conditional on $B_1,y$, a uniform $B_2$ makes $L$
uniform, since the displayed change of variables is a translation
in $\Lin(X,Y)$. Averaging in $B,y$ and using Lemma~\ref{average}
now gives
\[
  \E_{L,y} M(L,y)^n
     \le c_k^n 2^m(2-1/q)^d\,\E_B\sum_w h(A(B,w))^D
     \le c_k^n 2^{n-1} k .
\]
This is the asserted estimate.
\end{proof}

\section{How much mass remains after each choice?}\label{local}
The tuple count in~\eqref{eq:weight} gives very little at large $r$
if $f$ is concentrated on a small flat. The proof chooses $r$ from the
distribution of mass on the slice. It only needs the sizes of the
sets on which that mass is concentrated.

\begin{proof}[Proof of Lemma~\ref{slice}]
Write $S=S(A)>0$ and $\mu=\mu(A)$. The result is immediate for $S=0$.
For $0\le i\le m$ let
\[
   s_i=S^{-1}\max_{\substack{W\subseteq A\\ |W|=q^i}}
                \sum_{v\in W} f(v).
\]
Here $s_m=1$. Given an index $r$, choose a maximizing set $W$ of
size $q^r$. Suppose it has mass at least $aS$ and that after deleting
any $q^i$ points, $0\le i<r$, the remaining mass is at least $a_iS$.
We take all these lower bounds nonnegative.

\head{The successive choices.}
Set $L=S^P q^{-r(P-1)}$. On any subset of $W$ of mass at least $bS$,
H\"older gives a sum of $f^P$ at least $Lb^P$. In particular,
$\mu\ge La^P$. For the first point of a tuple we have the full
choice in $W$. Once $i+1$ affinely independent points have been
chosen, their affine span has exactly $q^i$ points. At most that
many points of $W$ are excluded at the next choice.
The lower bound for the remaining sum holds for every prefix.
Summing from the last choice back to the first gives
\[
 h(A)^D\ge q^{rD} L^{r+1}
            \Big(a\prod_{i=0}^{r-1}a_i\Big)^P .
\]
This includes $r=0$ with an empty product. Multiply by
$(\mu+q^{-1})^m\ge q^{-r}\mu^{m-r}$. Since $D-1=d$ and
$k(P-1)=d$, we have $q^{r(D-1)}L^k=S^n$. It follows that
\begin{equation}\label{eq:stop}
   h(A)^D(\mu+q^{-1})^m\ge
       S^n \Big(a^{k-r}\prod_{i=0}^{r-1}a_i\Big)^P .
\end{equation}

\head{A bound for small $k$.}
Take the least $r$ with $s_r\ge(r+1)/k$. Such an index exists.
For $i<r$ the mass that can be removed is at most $s_i S$,
so $s_r-s_i\ge1/k$. We may take $a=a_i=1/k$.
The factor multiplying $S^n$ in~\eqref{eq:stop} is then $k^{-n}$.

\head{A bound independent of $k$.}
Now take the least $r$ with
\[
                        s_r\ge\frac{k+r}{2k}.
\]
We may take $a=1/2$ and $a_i=(r-i)/(2k)$, since the threshold for
$i$ was missed. Earlier choices thus have more available mass. Their
product gives
\[
   a^{k-r}\prod_{i<r}a_i
    =\frac{r!\,k^{k-r}}{(2k)^k}
    \ge\frac{k!}{(2k)^k}\ge(2e)^{-k}.
\]
The first inequality uses $j\le k$ for $r<j\le k$. For the last one,
compare $\sum_{j=1}^k\log j$ with $\int_1^k\log x\,dx$.
Inserting the two bounds separately in~\eqref{eq:stop} proves the
lemma, since $kP=n$.
\end{proof}

\head{Example.}
If all the weight lies at one point then $s_0=1$ and $r=0$.
No second point is needed. In contrast, for constant weight on
the slice, $s_i=q^{i-m}\le1/2$ for $i<m$. With the second threshold
we reach $r=m$, except for a possible equality at $i=0$ when
$q^m=2$. The lemma handles both extremes with the same function $h$.

\section{The exact line constant on a graph chart}\label{sharp}
We prove Theorem~\ref{line}. Retain $D=d+1$ and put $A=2q-1$ in this
section. We use polynomial coefficients in independent variables
throughout, so the proof also applies in small characteristic.

\subsection{Independent conditions along lines}
Let $\nu:K^D\to\N$ prescribe nonnegative integer multiplicities.
At a point $P_0$ we record from a polynomial its coefficients about
$P_0$ of total order strictly less than $\nu(P_0)$. Put
\[
   N_D(u)=\#\{\gamma\in\N^D:|\gamma|<u\}
         =\binom{u+D-1}{D},\qquad N_D(0)=0,
\]
where $\N$ includes zero and $|\gamma|$ is the sum of the coordinates of $\gamma$.
The count follows by introducing one slack variable for $u>0$.
There are $\sum_{P_0}N_D(\nu(P_0))$ entries in the record.

Fix the intercepts $b_y$ and let $\sigma_y=\sum_t\nu(t,b_y+ty)$.
For $\alpha\in\N^d$, $y\in K^d$ form
\[
 H_{y,\alpha}(Y)=
 \prod_{j=1}^d\left((Y_j-y_j)^{\alpha_j}
          \prod_{c\in K\setminus\{y_j\}}(Y_j-c)^{\alpha_j+1}\right).
\]
The degree is $q|\alpha|+(q-1)d$. For $z\in K^d$ the coefficient of
$V^\beta$ in $H_{y,\alpha}(z+V)$ vanishes unless $\beta_j\ge\alpha_j$
for each $j$, with strict inequality when $z_j\ne y_j$.
At $(z,\beta)=(y,\alpha)$ the coefficient is nonzero.

\begin{lemma}\label{indep}
The coefficient records of the homogeneous polynomials
\[
       T^\ell H_{y,\alpha}(Y/T),\qquad
       q|\alpha|+(q-1)d\le\ell<\sigma_y-(q-1)|\alpha|,
\]
are linearly independent over $K$.
\end{lemma}
\begin{proof}
Suppose a nontrivial linear combination $F(T,Y)$ of the indicated
polynomials has zero record. Choose the largest degree $\ell$ with
an active term. Among the active terms of that degree choose
$(y,\alpha)$ with $|\alpha|$ smallest. Consider
\[
                  R(T)=[V^\alpha]F(T,b_y+Ty+V).
\]
Its degree is at most $\ell-|\alpha|$. We claim the coefficient of
that power of $T$ is nonzero. Any appearance of a component of $b_y$
lowers the total degree in $(T,V)$, so it cannot enter this coefficient.
A top-degree term indexed by $(z,\beta)$ contributes its scalar times
$[V^\alpha]H_{z,\beta}(y+V)$. This vanishes unless $\beta\le\alpha$
coordinatewise. By minimality we then have $\beta=\alpha$, which also
forces $z=y$ for a nonzero contribution. The chosen term survives.

At a point $(t,b_y+ty)$ the polynomial
$F(t+U,b_y+ty+Uy+V)$ has no term in $(U,V)$ of total degree below
$\nu(t,b_y+ty)$. This follows by a linear substitution in its
expansion at that point. Hence the multiplicity of $t$ as a root
of $R$ is at least $\max\{\nu(t,b_y+ty)-|\alpha|,0\}$. Summing gives
at least $\sigma_y-q|\alpha|>\ell-|\alpha|$ roots with multiplicity.
This contradicts the degree of the nonzero univariate polynomial $R$.
\end{proof}

\subsection{Counting the degrees}
\begin{proof}[Proof of Theorem~\ref{line}]
First let $g$ be nonnegative and integer valued. Write
$s_y=\sum_t g(t,b_y+ty)$. For each positive integer $M$ take
\[
               \nu(P_0)=\big(AM+(q-1)d\big)g(P_0).
\]
To count a subset of the independent columns of Lemma~\ref{indep},
choose
\[
  j\in\N,\quad \alpha\in\N^d,\quad j+|\alpha|<Ms_y,\qquad
  0\le i<A,\qquad
  \ell=(q-1)d+q|\alpha|+Aj+i ,
\]
where $i$ is integral. For fixed $y,\alpha$ the last formula recovers
$j,i$ by division with remainder. Its lower degree bound is immediate.
The upper bound follows from
\[
 \ell+(q-1)|\alpha|
   =(q-1)d+A(j+|\alpha|)+i
   <(q-1)d+AMs_y\le \sigma_y .
\]
The last inequality uses $s_y\ge1$ whenever there is a column to count.
This is where the degree drop $|\alpha|$ in the preceding lemma
has combined with $q|\alpha|$ to give $A=2q-1$.

Counting columns and rows yields
\begin{equation}\label{eq:simplex}
             A\sum_y N_D(Ms_y)\le\sum_{P_0}N_D(\nu(P_0)).
\end{equation}
The product formula for the binomial coefficient gives
$u^D\le D!\,N_D(u)\le(u+D-1)^D$. For $g(P_0)>0$ we have
$\nu(P_0)+D-1\le(AM+qd)g(P_0)$, and zero weights have no rows.
Consequently
\[
              AM^D\sum_y s_y^D\le(AM+qd)^D\sum_{P_0}g(P_0)^D .
\]
Divide by $AM^D$ and let $M$ tend to infinity. Division by the $q^d$
slopes gives~\eqref{eq:line}, since $D-1=d$. Homogeneity handles
nonnegative rational weights and continuity handles real ones.

For equality take $g(0,0)=q$, $g(0,z)=0$ for $z\ne0$ and $g(t,z)=1$
for $t\ne0$. With $b_y=0$ every line has mass $2q-1$, while
\[
              \sum_{t,z}g(t,z)^D=q^{d+1}+(q-1)q^d=q^d(2q-1).
\]
The ratio is $(2-1/q)^d$, as claimed.
\end{proof}

\section{All directions and all exponents}\label{finish}
\begin{proof}[Proof of Theorem~\ref{main}]
For $k\ge2$, Proposition~\ref{chart}, Lemma~\ref{slice} and
Theorem~\ref{line} prove the endpoint on one chart. For $k=1$ the
chart estimate follows directly from Theorem~\ref{line}, by choosing
the best intercept for each slope and using $(2-1/q)^{n-1}\le2^{n-1}$.

Fix an identification of $V$ with $K^n$ and let $\mathcal C$ denote
the chart. Apply the estimate to $f\circ G$ for a uniformly chosen
$G\in\operatorname{GL}(V)$. For each $U\in\mathcal C$ we have
$\T(f\circ G)(U)=\T f(GU)$, since $a\mapsto Ga$ permutes all
translation parameters. Also $GU$ is uniform on $\Gr_k(V)$ by
transitivity. Thus
\[
 \E_{G}\E_{U\in\mathcal C}(\T(f\circ G)(U))^n
       =\E_{W\in\Gr_k(V)}(\T f(W))^n .
\]
The input sum is unchanged, proving~\eqref{eq:endpoint}.

Write $B^n=k\,2^{n-1}\min(k,2e)^n$. The elementary inequality
$k\le2(5/4)^k$ holds by inspection up to four and then by induction
using $k+1\le 5k/4$. Hence $B^n\le (5e)^n$.

When $p=1$ the sum on any translate is at most $\sum_V|f|$.
For $1<p\le n/k$, assume $f\ge0$ with $\sum_V f^p=1$ and put
\[
            \theta=\frac{n(p-1)}{(n-k)p},\qquad r=\frac{pk}{n}.
\]
Then $0<\theta\le1$, $r\theta+p(1-\theta)=1$ and $s\theta\le n$.
Choose a maximizing translate $F_U$ for $f$ in direction $U$.
H\"older's inequality on that translate gives
\[
  \T f(U)\le
      \Big(\sum_{F_U} f^r\Big)^\theta
      \Big(\sum_{F_U} f^p\Big)^{1-\theta}
            \le \big(\T(f^r)(U)\big)^\theta .
\]
For $\theta=1$ use $r=1$ directly. Since direction measure is a
probability measure and $rn/k=p$, we obtain
\[
  \big(\E_U(\T f(U))^s\big)^{1/s}
        \le\big(\E_U(\T(f^r)(U))^n\big)^{\theta/n}
        \le B^\theta\le5e .
\]
Rescaling proves~\eqref{eq:main}. The zero function satisfies it directly.
\end{proof}

For lines, the same averaging argument preserves the upper bound
$(2-1/q)^{n-1}$ on the $n$th moment. The example from Section~\ref{sharp}
has smaller sums in directions excluded by the chart. It therefore
leaves the optimal all-direction constant undetermined. We make no
optimality claim for the uniform norm bound $5e$.

\section{Reading the formal statements}\label{formal}
The accompanying Lean~4 source uses counting sums. For a direct
comparison, begin with \code{expanded_estimate} in \code{Statement.lean}.
It expands the set of directions as the subtype of submodules of rank
$k$, and takes a supremum over the full ambient space. Its two sides
are those of~\eqref{eq:main} with $p=n/k$ and $s=n$, raised to the
$n$th power and multiplied by $|\Gr_k(V)|$.

\head{The plane theorem.}
In the namespace \code{FiniteKakeya}, \code{finite_eot} gives the more precise
bound~\eqref{eq:endpoint}. The definition of \code{chartConstant}
in \code{FieldGraph.lean} uses $m=k-1$ and $d=n-k$.
The declarations \code{finite_eot_range} and \code{finite_eot_infty}
in \code{Range.lean} give the finite exponents and the pointwise
$\ell^1$ estimate. The formal range $1\le k<n$ excludes the elementary
identity for $k=n$.

\head{The line theorem.}
The declaration \code{line_constant_iff} in \code{Equality.lean}
characterizes the admissible constants in~\eqref{eq:line}.
There $K^d$ is represented by functions on an index set of cardinality
$d$. The definition of \code{LineBound} sums over slopes and multiplies
the right side by their number. Thus \code{sharpFactor} multiplies
the moment. The sharp norm factor is $(2-1/q)^{d/(d+1)}$.

\head{Reproduction.}
The source package includes the Lean~4.34.1 toolchain specification,
the pinned Mathlib revision and instructions for a clean build and
kernel replay. The proof imports no Euclidean Kakeya estimate.

\phantomsection
\end{document}